\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{ink}{HTML}{123E61}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={From minimum witness depth to average-case hardness for Boolean formulas},pdfauthor={Yan Ru Pei},pdfkeywords={circuit complexity, Boolean formulas, average-case hardness, NC1, nondeterministic time, truth tables}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title{From minimum witness depth to average-case\\hardness for Boolean formulas}
\author{Yan Ru Pei\\[.2em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 26, 2026\\[.25em]\small\href{https://doi.org/10.5281/zenodo.25664129}{\nolinkurl{https://doi.org/10.5281/zenodo.25664129}}}
\begin{document}
\maketitle

\begin{abstract}
Consider a polynomial-time verifier on a unary parameter $h$ and
an explicit truth table on $h+O(\log h)$ bits. Suppose that the
minimum De Morgan depth among accepted tables, divided by $\log h$,
is unbounded over the nonempty lengths. We give a self-contained
adaptation of the transfer in AI Complexity Notes~4. It produces one
advice-free, oracle-free language in nondeterministic time
$2^{N^{o(1)}}$ and one infinite set of lengths. For every fixed
positive integer $a$, eventually on this set every binary Boolean
formula with at most $N^a$ leaves has absolute uniform sign
correlation at most $N^{-a}$ with the language. A delayed enumeration
supplies the clock without a lower rate of growth. A polynomial-size
field suffices for the consistency tests.
\end{abstract}

\section{Introduction}

Suppose that one can verify a property of a Boolean function by
reading its truth table. At some arities every table passing the test
requires large depth. How much information about those arities and
their depth lower bounds is needed to construct an average-case hard
language? A nondeterministic machine can guess and check a table.
It cannot simply guess how much work to do. Its running time must be
bounded on every branch, even at lengths where the verifier accepts
easy tables.

We isolate the hypothesis used in a qualitative version of the
transfer of AI Complexity Notes~4~\cite{ACN4}. Unboundedness of a
single sequence of minimum depths, normalized by the logarithm of
the parameter, suffices. The machine uses neither a prescribed rate
of divergence nor a procedure for locating the hard lengths.

\subsection{Statement}

All logarithms are binary. A binary Boolean formula is a tree with
literals or constants at its leaves and arbitrary two-input Boolean
gates. Its depth is the largest number of gates along a path.
Write $D(f)$ for minimum depth in this basis. Sharing subexpressions
does not change minimum depth, since a circuit can be unfolded.
Write $D_{\rm DM}(f)$ for minimum depth when gates are restricted to
AND and OR, again with free literals and constants.
For Boolean functions on $N$ bits put
\[
 \rho(f,g)=\left|2^{-N}\sum_{x\in\{0,1\}^N}(-1)^{f(x)+g(x)}\right|.
\]

\begin{theorem}\label{thm:transfer}
Let $V$ be a fixed deterministic polynomial-time verifier on
$(1^h,w)$, where the table $w$ is explicit and time is measured
in the combined input length. For any choice of positive integers
$p(h)=h+O(\log h)$, let
\[
 W_h=\{w:\{0,1\}^{p(h)}\to\{0,1\}\mid V(1^h,w)=1\}.
\]
View the table bits in lexicographic address order. Assume
\begin{equation}\label{eq:hyp}
 \sup_{\substack{h\ge2\\W_h\ne\varnothing}}
       \frac{\min_{w\in W_h}D_{\rm DM}(w)}{\log h}=\infty .
\end{equation}
Then there exist a single language $U$ decided in nondeterministic
time $2^{N^{o(1)}}$ without advice or oracles and an infinite set
$I$ of input lengths such that, for every positive integer $a$,
for all sufficiently large $N\in I$,
\[
 \rho(U|_{\{0,1\}^N},Q)\le N^{-a}
 \quad\text{for every binary Boolean formula $Q$ with at most $N^a$ leaves}.
\]
The designated arity function $p$ need not be supplied to the machine.
\end{theorem}

The time bound holds on \emph{all} lengths. The same set $I$ works
for every $a$. The minimum in \eqref{eq:hyp} is essential to the
argument, since an incorrect accepting branch could use any accepted
table. The theorem leaves the construction of a verifier satisfying
\eqref{eq:hyp} as a separate problem.

\subsection{Relation to earlier work and proof plan}

AI Complexity Notes~4~\cite[Sections~2--4 and~7]{ACN4} gives a
stronger quantitative separation using a specific witness family.
Its effective scales and its proof of the depth transfer already
suggest the qualitative implication. In particular, its Section~4
uses delayed enumeration and its Theorem~7.7 uses strict records and
a fourth root for a size measure. We adapt these devices to minimum
depth for arbitrary verifiers. We restate and prove the ingredients
we need so that the implication can be used independently of that
paper's witness construction or separation claim.

The proof has two parts. First, a delayed search sets a time budget
that grows slowly everywhere and leaves room for a depth lower bound
at strict records. Second, a polynomial chain represents a hard
function by successive steps, ending in a shallow function. Such
chains underlie the reductions of Trevisan and Vadhan~\cite[Lemma~4.1]{TV}
and Chen~\cite[Section~9]{Chen}. Here the consistency test uses only
a field of size quadratic in the chain parameter. In particular it can
evaluate an interpolant at all possible challenges in parallel.

At a strict record, the accepted table supplies samples that certify
any proposed shallow suffix of the chain. If the whole chain is shallow,
the machine realizes the hard function itself at an even length.
Otherwise the first polynomial after the last deep one is still deep
enough to amplify at an odd length. The proof selects a length for
each record. The machine implements both formats.

\section{Choosing the time budget}\label{sec:records}

\subsection{Removing the arity parameter}

It suffices to prove the theorem with $p(h)=h$. On unary parameter
$H$ a new verifier expects a table on $H$ bits. Decode
$h=\lfloor\sqrt H\rfloor$ and $r=H-h^2$. Reject unless
$h\ge2$ and $h/2\le r\le2h$. Restrict the table to its first $r$
address bits by setting the other bits to zero. Run $V$ at $h$ on
the resulting explicit table. This takes polynomial time in the
new input length. One can enforce a fixed polynomial timeout even
if the original bound is promised only on the designated arities.

For all sufficiently large $h$, the parameter $H=h^2+p(h)$ decodes
to $h,r=p(h)$, since $2h<(h+1)^2-h^2$. Restriction cannot increase
depth, and every old table extends by ignoring the extra bits.
Thus nonemptiness and the minimum depth agree exactly at these pairs.
As $\log H\le3\log h$, the new ratio is unbounded. Additional easy
lengths cannot change this. We henceforth rename the new parameter
$h$ and use tables on $h$ bits.

\subsection{Delayed records}

Let $u=\lceil\log h\rceil$. Set $Z(h)=0$ if $W_h$ is empty and
otherwise put
\[
 Z(h)=\left\lfloor\frac{\min_{w\in W_h}D_{\rm DM}(w)}{u}\right\rfloor .
\]
This sequence is unbounded by \eqref{eq:hyp}. A fixed enumerator
outputs $Z(2),Z(3),\ldots$ in order. At each index it tests every
table and computes the minimum depths of accepted tables by exhaustive
formula search in increasing depth. This process terminates at each
index since a disjunctive normal form always exists.

Run this enumerator for $h$ steps, stopping before index $h$. Let
$Y(h)$ be the maximum of zero and all fully emitted values. Use
\[
 A=A(h)=\min\left\{\max\{1,\lfloor\log\lfloor\log h\rfloor\rfloor\},
                  1+\lfloor Y(h)^{1/4}\rfloor\right\}.
\]
Simulation and arithmetic take polynomial time in $h$. The completed
prefix can only grow with $h$, and each fixed value eventually belongs
to it permanently. Thus $A$ is nondecreasing and tends to infinity.
Infinitely many $h$ are strict positive records, meaning
$Z(h)>\max(\{0\}\cup\{Z(i):2\le i<h\})$. Along those records
$Y(h)<Z(h)$ and
\begin{equation}\label{eq:ratio}
 \frac{Z(h)}{A^3}\ge\frac{Z(h)}{(1+Z(h)^{1/4})^3}\longrightarrow\infty .
\end{equation}
The machine computes $A$ without testing the record condition.

Define three integer parameters
\begin{equation}\label{eq:scales}
                  m=128Au,\qquad b=Am,\qquad d=Ab .
\end{equation}
They set the padding, the depth of a diagonal construction and the
depth allowed in a certificate, respectively. They are all
$O(u^4)=o(h)$, with $b/d\to0$. For every Boolean function $f$,
$D_{\rm DM}(f)\le2D(f)$. Indeed maintain both polarities of every
gate. Each binary truth table with at most two ones is a disjunction
of at most two minterms. With more ones, it is constant or has a
single forbidden assignment. Both polarities thus cost at most two
levels. At a strict record, every $w\in W_h$ satisfies
\begin{equation}\label{eq:hard-record}
            \frac{D(w)}{d}\ge \frac{Z(h)}{256A^3}\longrightarrow\infty.
\end{equation}
We next prove the certification machinery used with this margin.
\section{A polynomial chain over a small field}\label{sec:chain}

We encode a polynomial-space computation by a sequence of functions
whose depths can drop by only a logarithmic term at each step.
We follow Chen's downward self-reduction~\cite{Chen} in the form used
in \cite[Sections~2 and~3.2]{ACN4}. We give the construction here to
control the field size. With only $O(s^2)$ field elements we can later evaluate
an interpolant at \emph{every} field element in parallel. To keep the
last polynomial shallow, we encode the conjunction of the clauses by a
universal choice of clause weights.

Write $z[a]$ for coordinate $a$ of $z$ and $z[a\leftarrow u]$ for the
point obtained by replacing that coordinate by $u$. We identify Boolean
values with $0,1$ in the field. We measure $D$ in the full binary basis
with free literals and constants, and write $D_*$ for the maximum of $D$
over the output bits in the chosen binary basis.

\begin{lemma}[Polynomial chain]\label{lem:chain}
Fix a language $L$ decided by a deterministic polynomial-space machine.
There are positive integers $C,K_7$ with the following properties.
For each integer $b\ge 1$, let $n=2^{10b}$. There is an integer
$s=s(b)\ge 8$ with $s<2^{Cb}$ and $s(b)\to\infty$. Put
\[
 B=\lceil\log(8s^2)\rceil,\qquad q=2^B,\qquad
 K=\mathbb F_q,\qquad \ell=\log(s+1).
\]
In particular $B\le3s$ and $8s^2\le q<16s^2$.
There are polynomials $P_1,\ldots,P_s\colon K^s\to K$ of total degree
at most $s$ and a map $x\mapsto z(x)$ from $\{0,1\}^n$ into $K^s$
such that $P_1(z(x))=L(x)$. For each $j<s$ there are a coordinate $a_j$
and a constant-size expression $S_j$ in field addition, subtraction and
multiplication satisfying
\begin{equation}\label{eq:chain-step}
 P_j(z)=S_j\bigl(z[a_j],P_{j+1}(z[a_j\leftarrow 0]),
                         P_{j+1}(z[a_j\leftarrow 1])\bigr).
\end{equation}
With $D_j=D_*(P_j)$ we have
\[
 D_s\le K_7\ell,\qquad D_j\le D_{j+1}+K_7\ell\quad (1\le j<s).
\]
In time $2^{O(b)}$ one can compute $s$, construct a binary linear
representation of $K$, list the $a_j,S_j$, and supply an evaluator for
$P_s$ running in time polynomial in $s$. Computing $z(x)$ also takes
time $2^{O(b)}$.
\end{lemma}

\begin{proof}
\emph{From configurations to clauses.}
Arrange that on acceptance the machine erases its tapes, including a
writable copy of the input, resets its heads, and enters a single
accepting configuration with a self-loop. Encode a configuration by
$m=\operatorname{poly}(n)$ bits, so that the initial configuration consists
of literals and constants. Validity and the one-step transition relation
$R_0(X,Y)$ have polynomial-size circuits constructible in polynomial time.
One checks the state and head positions, the fixed transition rule at
the scanned cells and equality at the unchanged cells. A halting
deterministic computation cannot repeat a configuration before halting.
Thus acceptance is equivalent to reaching the accepting configuration in
exactly $2^m$ steps, using the self-loop if necessary.

For paths of length $2^{k+1}$ use fresh $m$-bit vectors $V,R,T$ and put
\[
 R_{k+1}(X,Y)=
 \exists V\,\forall R\,\forall T\,
 \Bigl(\bigl((R=X\land T=V)\lor(R=V\land T=Y)\bigr)
          \ \Longrightarrow\ R_k(R,T)\Bigr).
\]
The two designated pairs enforce the two halves of the path through $V$.
This recursion uses only one copy of $R_k$. Its quantifiers can move
across the implication because the bound variables are fresh and their
domains are nonempty. Applying $R_m$ to the initial and accepting
configurations gives a polynomial-size prenex description with free input
$x$. Convert the quantifier-free binary circuit to clauses of width at most
three by adding a final existential variable for each gate. Exclude each
inconsistent assignment to the gate and its inputs by a clause, and
require the output by a unit clause. For each assignment to the earlier
variables the gate values are forced, so the existential block preserves
the value of the circuit.

\emph{A shallow terminal polynomial.}
For clauses $C_1,\ldots,C_c$ append a universal block of bits
$w_1,\ldots,w_c$ \emph{after} the existential gate variables. Over a field
of characteristic two put
\begin{equation}\label{eq:chain-terminal}
 P_s=1+\sum_{r=1}^c w_r\prod_{\lambda\in C_r}(1-\lambda),
\end{equation}
where a negative literal on $x_a$ means $1-x_a$, and likewise for bound
variables. On Boolean inputs the product indicates a failed clause.
If all clauses hold, the value is $1$ for every choice of weights.
If clause $r$ fails, the $r$th unit vector of weights gives $0$.
Thus universal quantification over the weights implements the conjunction.
The order of the two final blocks ensures that the same gate assignment
must work for every choice of weights. The total degree is at most four.

\emph{Eliminating variables.}
Following the arithmetization of quantified Boolean formulas
in~\cite{Shamir}, we process the quantifiers from the inside out.
To control the degree we interleave the eliminations with
multilinearization. For a current polynomial $Q$ set
$Q_\beta=Q(z[a\leftarrow\beta])$ for $\beta\in\{0,1\}$. The three
operations used in~\eqref{eq:chain-step} are
\[
 (1-z[a])Q_0+z[a]Q_1,\qquad Q_0Q_1,\qquad
 1-(1-Q_0)(1-Q_1).
\]
The first replaces every positive power of $z[a]$ by $z[a]$ and preserves
the values on the Boolean cube. The other two eliminate a universal or an
existential variable, respectively. Apply the first operation once in
each variable before the first elimination and again in each variable
after every elimination. If there are $v$ variables including the free
ones and the weights, the degree just before each elimination is at most
$v$. An elimination at most doubles this bound, and multilinearization
never increases total degree. Thus all degrees are at most $\max(4,2v)$,
and there are $O((v+1)^2)$ operations.

Choose $s$ polynomial in $n$ large enough to dominate $8$, $v+1$, $c$,
the degree bound and one plus the number of operations. Index the
polynomials backwards from $P_s$, adding unused coordinates and repeating
multilinearization on a dummy coordinate at the outer end to reach $P_1$.
For $z(x)$ put $x$ in the free coordinates and zero elsewhere. The
eliminations give $P_1(z(x))=L(x)$. All descriptions so far take
polynomial time in $n$. Since $v\ge n$, we have $s\to\infty$ and can
choose a fixed $C$ with $s<2^{Cb}$ for all $b\ge1$.

\emph{Fields and depth.}
For any extension degree $r\ge1$ we can find a monic irreducible binary
polynomial of degree $r$ by trial division in time $2^{O(r)}$.
Indeed, the roots of $X^{2^r}-X$ in a splitting field form a field by
the Frobenius identity, and are distinct by the derivative test.
An element of degree $j<r$ generates a subfield of size $2^j$, so
$j$ divides $r$ and the element is a root of $X^{2^j}-X$.
The union of these root sets has size at most
$\sum_{j=1}^{\lfloor r/2\rfloor}2^j<2^r$. An element outside the union
has degree $r$. With $r=B$ this search takes polynomial time in $s$.
The quotient by the polynomial supplies a binary linear basis.

Field addition is bitwise XOR. Each bit of a product is an XOR of at most
$B^2$ pairwise bit products by bilinearity. Thus boundedly many field
operations have depth $O(\log(B+1))$, and the sum in
\eqref{eq:chain-terminal} adds $O(\ell)$ depth by balanced XOR trees.
This also gives the claimed terminal evaluator. In
\eqref{eq:chain-step} the two substituted evaluations run in parallel
with only literals and constants at their inputs. Applying $S_j$ to
their outputs adds $O(\ell)$ depth. A single integer $K_7$ covers both
bounds.
\end{proof}

\section{Recovering a polynomial from correlation}\label{sec:recovery}

The same amplification argument serves twice. It turns a lower bound on
the depth of a chain polynomial into a correlation bound, and it lets us
recover a table from a test that distinguishes the samples constructed
below. We give the binary-depth argument of
\cite[Section~3.2, \emph{Amplification and polynomial recovery}]{ACN4}.
The field hypotheses here allow both applications.

For a polynomial $P\colon K^s\to K$ write
\[
 \Phi_P(z,y)=\langle P(z),y\rangle_{\mathbb F_2},\qquad
 \Phi_P^{\oplus t}((z_r,y_r)_{r=1}^t)
      =\bigoplus_{r=1}^t\Phi_P(z_r,y_r),
\]
using the $B$ bits of $P(z)$ in a binary linear basis and a mask
$y\in\{0,1\}^B$. Each block has $(s+1)B$ bits. As usual,
$\rho(f,G)=|\mathbb E[(-1)^{f+G}]|$ for uniform inputs.

\begin{lemma}[Recovery with additive depth loss]\label{lem:recovery}
There is an absolute positive integer $K_1$ with the following property.
Let $s\ge1$, $|K|=2^B$, $B\le3s$, $2^B\ge s+2$ and let $P$ have total
degree at most $s$. For every integer $e\ge1$, put
$t=512(e+1)(s+1)^2$. Every Boolean function $Q$ on $t$ blocks satisfies
\[
 \rho(\Phi_P^{\oplus t},Q)>2^{-e}
 \quad\Longrightarrow\quad
 D_*(P)\le D(Q)+K_1(e+\log(s+1)).
\]
\end{lemma}

\begin{proof}
We first obtain a predictor for one block with small uniform error.
We then correct it at every point by interpolation. The random choices
in both steps will be fixed to prove a nonuniform depth bound.

\emph{A predictor for one block.}
We use the hard-core method of Impagliazzo~\cite{Impagliazzo}.
Write $\nu$ for the uniform distribution on one block and put
\[
 \delta=\frac{1}{128(s+1)^2},\qquad
 \lambda=\delta/2,\qquad \eta=2^{-e-1}.
\]
Let $\mathcal P$ be the finite set of single-block Boolean functions of
depth at most $D(Q)$. For every probability measure $\mu$ with
$\lambda\mu\le\nu$ pointwise, some $A\in\mathcal P$ satisfies
\begin{equation}\label{eq:chain-bias}
 c_A(\mu):=\mathbb E_\mu[(-1)^{\Phi_P+A}]>\eta.
\end{equation}
Indeed, if this fails for some $\mu$, then $|c_A(\mu)|\le\eta$ for
every $A$, since complementing a literal or an output gate costs no
depth. Write $\nu=\lambda\mu+(1-\lambda)\nu'$ and expand the product
distribution on the $t$ blocks. In each term containing a $\mu$-block,
fix all other blocks. This restricts $Q$ to a member of $\mathcal P$,
and the other summands of the XOR contribute a fixed sign. The absolute
correlation on that term is therefore at most $\eta$. The term with no
$\mu$-block has weight at most
\[
 (1-\lambda)^t\le\exp(-\lambda t)=\exp(-2(e+1))\le\eta.
\]
The full correlation is at most $2\eta=2^{-e}$, a contradiction.

We need one mixture of predictors that works for all $\mu$ at once.
The vectors $(c_A(\mu))_{A\in\mathcal P}$ form a compact convex set
disjoint from the closed set $\{x:x_A\le\eta\ \text{for all }A\}$
by~\eqref{eq:chain-bias}. Take a nearest pair $v,w$ in these two sets,
respectively. Since $w_A=\min(v_A,\eta)$, the vector $a=v-w$ is
nonnegative and nonzero. For every correlation vector $x$, moving from
$v$ towards $x$ cannot decrease the squared distance to $w$ to first
order. Thus
\[
 a\cdot x\ge a\cdot v>a\cdot w=\eta\sum_A a_A.
\]
Normalizing $a$ gives a distribution on $A$ with mean signed correlation
greater than $\eta$ against every allowed $\mu$. Consequently the set of
points where $\mathbb E_A[(-1)^{\Phi_P+A}]\le\eta$ has $\nu$-mass less
than $\lambda$. Otherwise conditioning $\nu$ on that set would give an
allowed $\mu$.

Take the least odd $k\ge4/(\delta\eta^2)$ and draw $k$ predictors
independently from this distribution. At each point outside the exceptional
set, the mean of the $k$ agreement signs has expectation greater than
$\eta$ and variance at most $1/k$. The majority errs there with probability
at most $1/(k\eta^2)\le\delta/4$. The expected uniform error is below
$\lambda+\delta/4<\delta$, so some fixed majority $Q'$ has error below
$\delta$.

Majority on $k$ bits takes binary depth $O(\log(k+1))$. Start with $k$
rows of width $\lceil\log(k+1)\rceil$ holding one bit each. Compress
disjoint triples in parallel into two rows by forming the bitwise sum
modulo two and the shifted carry, in constant depth per round.
The rows are nonnegative and their sum is at most $k$, so this width
suffices throughout. After $O(\log(k+1))$ rounds, add the last two rows
by ripple carry and compare with the threshold. We obtain
\[
 D(Q')\le D(Q)+O(e+\log(s+1)).
\]

\emph{Exact correction.}
Fix a point $z\in K^s$ and draw a uniform $v\in K^s$. Choose $s+1$
distinct fixed nonzero scalars $\tau_r$ and put $x_r=z+\tau_r v$.
For each $r$ and bit index $j$ estimate bit $j$ of $P(x_r)$ by
\[
 Q'(x_r,y_{r,j})\oplus Q'(x_r,y_{r,j}\oplus e_j),
\]
where $e_j$ is the $j$th unit vector and the masks $y_{r,j}$ are
independent and uniform, also independent of $v$. For correct answers
the two inner products cancel except at bit $j$. Each query is marginally
uniform since $\tau_r\ne0$, so the probability of any error is at most
$2B(s+1)\delta<1/8$. On success we recover $P(z)$ by interpolating
$X\mapsto P(z+Xv)$, of degree at most $s$, at zero from these $s+1$
values.

With $R=2sB+3$ independent trials, the probability that at least half
fail at the given $z$ is at most $2^R(1/8)^{R/2}=2^{-R/2}$, by summing
over subsets of trials. Multiplying by $2^{sB}$ gives less than one.
Hence a single fixing gives a strict majority of correct words at every
$z$. For fixed coins the translations of $z$ use only literals and the
masks are constants. Interpolation at zero is a fixed field-linear
combination, hence a binary linear map. Balanced XOR trees and the
final bitwise majority add $O(\log(s+1))$ depth since $B\le3s$.
Combining the two bounds proves the lemma.
\end{proof}

\section{Samples from an explicit table}\label{sec:samples}

We use the Nisan--Wigderson construction~\cite{NW} in the form of
\cite[Section~3.2, \emph{Nisan--Wigderson samples from an explicit table}]{ACN4}.
Here the enumeration algorithm receives its output length $M$ as an
input. The proof works directly at the address length $p$ of the given
table.

\begin{lemma}[Sample enumeration and reconstruction]\label{lem:samples}
Let $p=h+O(\log h)$ and $M\ge1$ be integers with $\log M=o(p)$ as
$h\to\infty$. Given $M$ and an explicit table
$w\colon\{0,1\}^p\to\{0,1\}$, a deterministic algorithm enumerates a
multiset $\mathcal S(w,M)$ of $M$-bit strings. For all sufficiently
large $h$, it enumerates at most $2^{2h^{12}}$ strings in total time at
most $2^{h^{20}}$. There is an absolute positive integer $K_5$ such
that for every Boolean test $T$ on $M$ bits, if
\[
 \left|\mathbb E_{X\sim\mathcal S(w,M)} T(X)
      -\mathbb E_{X\sim U_M} T(X)\right|>1/8,
\]
then
\[
 D(w)\le D(T)+K_5\bigl(\log(M+1)+\log(p+1)\bigr).
\]
Both draws are uniform, counting multiplicities for $\mathcal S(w,M)$
and using the whole cube for $U_M$.
\end{lemma}

\begin{proof}
\emph{Encoding the table.}
Over the binary field of dimension $B_p=\lceil\log(p+2)\rceil$ take
the multilinear extension
\[
 P(z)=\sum_{a\in\{0,1\}^p}w(a)
       \prod_{j:a_j=1}z_j\prod_{j:a_j=0}(1-z_j).
\]
It has degree at most $p$ and agrees with $w$ on Boolean points.
Encoding each input bit by zero or the field unit takes only literals
and constants. Reading any coordinate where the unit has a one yields
$D(w)\le D_*(P)$. Since $B_p\le3p$ and $2^{B_p}\ge p+2$, we may use
Lemma~\ref{lem:recovery} with $s=p$. Put
\[
 e'=\lceil\log(16M)\rceil,\qquad
 t'=512(e'+1)(p+1)^2,\qquad g=\Phi_P^{\oplus t'}.
\]
The input length of $g$ is $v=t'(p+1)B_p$. As $e'=o(p)$ and
$p=\Theta(h)$ we have $v\le h^6$ for all sufficiently large $h$.

\emph{Enumerating samples.}
Use a second field of order $Q_0=2^{\lceil\log v\rceil}$. Take $v$
distinct field elements as row indices and the entire field as column
indices. Choose the first $M$ polynomials of degree at most $e'$ in
coefficient order. There are $Q_0^{e'+1}\ge M$ choices. By the
univariate root bound their graphs on these rows have pairwise
intersection at most $e'$. For each binary filling of the grid, read
the $v$ bits along each graph in row order and apply $g$ to them.
The $M$ outputs, in graph order, form one sample.

The field searches in Lemma~\ref{lem:chain} take polynomial time in
$h$ here. There are $vQ_0<2v^2\le2h^{12}$ cells. On each filling,
producing the $M$ graphs and evaluating $g$ on them takes $2^{O(h)}$
time, since $M=2^{o(h)}$ and each evaluation of $P$ by its defining
sum takes $2^p\operatorname{poly}(h)$ time. These estimates give the
claimed bounds on the number of samples and total time.

\emph{Reconstruction.}
Start with $M$ independent uniform bits and replace them from left to
right by the graph outputs of a common uniform grid filling. A gap
greater than $1/8$ implies that some replacement changes the expected
test value in absolute value by more than $1/(8M)$. By averaging in
the direction of that change, fix the cells outside the current graph
and the independent suffix bits while preserving this strict bound.
The current graph still carries $v$ independent uniform bits $z$.
Each earlier output now depends on at most $e'$ bits of $z$. A balanced
disjunctive normal form with at most $2^{e'}$ terms of width at most
$e'$ computes it in depth $O(e'+1)$. Constants cover empty cases.

For $\beta\in\{0,1\}$ let $T_\beta(z)$ be the resulting test with the
current slot set to $\beta$. The earlier outputs run in parallel, so
$D(T_\beta)\le D(T)+O(e'+1)$. Writing Boolean values as integers,
the signed change from this replacement is
\[
 \mathbb E_z\bigl[(g-1/2)(T_1-T_0)\bigr]
  =\tfrac14\mathbb E_z\bigl[(-1)^{g+T_1}-(-1)^{g+T_0}\bigr].
\]
It follows that $\rho(g,T_\beta)>1/(4M)>2^{-e'}$ for at least one
$\beta$. Lemma~\ref{lem:recovery} now gives
\[
 D(w)\le D_*(P)\le D(T)+O(e'+1)+K_1(e'+\log(p+1)),
\]
which proves the bound with a fixed $K_5$. The argument permits $T$ to
depend on $w$.
\end{proof}

\section{Checking a fixed suffix of the chain}\label{sec:suffix}

Return to the field and polynomials of Lemma~\ref{lem:chain}.
The test of \cite[Section~3.2, \emph{Soundness of sample-certified
suffixes}]{ACN4} checks a claimed value of $P_i$ by following a sequence
of random coordinate replacements. The proof of soundness follows the
replacements in order. To bound the depth of the test, we will perform
all the checks in parallel.

Fix $1\le i\le s$, a point $z\in K^s$, an integer $d\ge1$ and a tuple
$H_i,\ldots,H_s$ of proposed maps $K^s\to K$. Each map is given by
$B$ formulas on $sB$ input bits. We check the syntax and the depth bound
$d$ for each formula, allowing at most $2^{d+1}$ nodes per formula.
There is no assumption that the proposed maps have low degree.

Set $M=sB$. Parse the first $(s-i)B$ bits of an $M$-bit string into
field elements $u_i,\ldots,u_{s-1}$, ignoring spare bits. Under uniform
sampling these challenges are independent and uniform in $K$.
Set $z_i=z$ and $z_{j+1}=z_j[a_j\leftarrow u_j]$.
Fix $s+1$ distinct field elements including $0$ and $1$. For each
$i\le j<s$, interpolate the values of
$X\mapsto H_{j+1}(z_j[a_j\leftarrow X])$ at these elements by the
unique polynomial $R_j$ of degree at most $s$. The test $T$ requires
\begin{align*}
 H_j(z_j)&=S_j\bigl(z_j[a_j],R_j(0),R_j(1)\bigr),\\
 R_j(u_j)&=H_{j+1}(z_{j+1})
\end{align*}
at each such $j$, and $H_s(z_s)=P_s(z_s)$ at the end.

\begin{lemma}[Pointwise certification]\label{lem:suffix}
There are fixed positive integers $K_T,K_9$ with the following
properties. The true maps $H_j=P_j$ for $i\le j\le s$ satisfy the test
equalities on every string. They admit a legal tuple of descriptions
when $D_j\le d$ throughout the suffix. If $H_i(z)\ne P_i(z)$, the test accepts a uniform string
with probability at most $s^2/q\le1/8$. As a function of the $M$ bits,
$T$ has depth at most $d+K_T\ell$. Given the descriptions, each test
takes deterministic time polynomial in $s$ and $2^d$ per point and
sample.

Let $p=h+O(\log h)$ and $\log(sB)=o(p)$. For all sufficiently large
$h$, every explicit table $w$ on $p$ bits and every fixed choice
of $i,z,H_i,\ldots,H_s$ satisfy the following implication. If $T$ passes
on \emph{all} samples in $\mathcal S(w,sB)$ and $H_i(z)\ne P_i(z)$,
then
\[
 D(w)\le d+K_9\bigl(\ell+\log(p+1)\bigr).
\]
The tuple and point may depend on $w$ and must stay fixed throughout
the enumeration.
\end{lemma}

\begin{proof}
For a true tuple, the restriction
$X\mapsto P_{j+1}(z_j[a_j\leftarrow X])$ has degree at most $s$.
It therefore agrees everywhere with $R_j$, and
\eqref{eq:chain-step} gives the first equality of the test. The other
equalities follow directly.

Suppose the initial value is false. If $i=s$, the terminal check rejects.
Otherwise, condition at stage $j<s$ on all preceding coins and suppose
$H_j(z_j)\ne P_j(z_j)$. If the first equality holds, $R_j$ disagrees
with the true restriction at $0$ or $1$ by~\eqref{eq:chain-step}.
Both polynomials are fixed before drawing $u_j$. Their difference is
nonzero of degree at most $s$, so agreement at the fresh uniform $u_j$
has conditional probability at most $s/q$. Unless they agree there,
the second check either rejects or forces
$H_{j+1}(z_{j+1})\ne P_{j+1}(z_{j+1})$. Since a surviving error at
stage $s$ is detected, acceptance requires such an agreement at some
stage carrying a false value. The union bound gives probability at most
$(s-i)s/q\le s^2/q\le1/8$.

For the depth bound, each coordinate of $z_j$ is a constant or the
latest earlier challenge written to that coordinate. The index of that
challenge depends only on the fixed sequence of $a_j$. Thus all
arguments to the proposed formulas, including those at interpolation
points, use only wires and constants. All formula evaluations together
have depth at most $d$.

It remains to evaluate $R_j$ at the \emph{variable} point $u_j$.
For each $\alpha\in K$ separately, Lagrange interpolation expresses
$R_j(\alpha)$ as a linear combination of the $s+1$ values with fixed
field coefficients. Each output bit is therefore a fixed XOR of at
most $(s+1)B$ bits. Form all $q$ answers in parallel. For each bit,
gate the answer at $\alpha$ by the equality $u_j=\alpha$ and take a
balanced OR over $\alpha$. This adds $O(\ell)$ depth because
$q<16s^2$. The operations $S_j$, the terminal evaluation, comparisons
and the balanced conjunction of the checks also cost $O(\ell)$ depth
by Lemma~\ref{lem:chain}. This gives the bound with $K_T$. The formulas
have at most $2^{d+1}$ nodes each, and both the number of evaluations
and the cost of computing interpolation coefficients are polynomial in
$s$. This proves the stated time bound.

Finally, if a false initial value passes every sample, the acceptance
gap is at least $7/8$. Lemma~\ref{lem:samples} implies
\[
 D(w)\le d+K_T\ell+K_5\bigl(\log(sB+1)+\log(p+1)\bigr).
\]
Since $B\le3s$ and $sB+1\le(s+1)^3$, we can take $K_9=K_T+3K_5$.
\end{proof}

In particular, when $D(w)>d+K_9(\ell+\log(p+1))$, every passing tuple
gives the correct value at the tested point. This implication applies
separately at each point, even when the table and tuple were chosen
after seeing the entire input.

\section{One machine for all lengths}\label{sec:machine}

We now combine the ingredients in the depth argument of
\cite[Sections~3--4]{ACN4}. The thresholds in \eqref{eq:scales}
separate the running-time requirement from the two correlation
requirements.

\subsection{A diagonal function}

For $b\ge1$ define $J_b$ to be the lexicographically first truth
table on $10b$ bits having correlation at most $2^{-b}$ with every
depth-at-most-$b$ function, using the zero table if there is none.
For all sufficiently large $b$ the first alternative holds.
Indeed, by unfolding, there are at most
$2^{O(2^b\log(b+1))}$ such functions. One can label the positions
of a complete binary tree of depth $b$ by gate types, literals,
constants or a blank symbol. For a random truth table and a fixed
competitor the correlation is the magnitude of the average of
$2^{10b}$ independent uniform signs. The probability that it exceeds
$2^{-b}$ is at most $2\exp(-2^{8b-1})$. This follows by applying
Markov's inequality to the exponential of either signed sum with
parameter $2^{-b}$, using $\cosh x\le\exp(x^2/2)$.
A union bound proves existence.

Define $L$ on inputs of length $n=2^{10b}$ to return $J_b$ on
the first $10b$ bits, and zero at other lengths. It uses polynomial
space in $n$. Enumerate candidate tables of $n$ bits and all the
tree descriptions above, tallying signs by exact integer arithmetic.
This is the padded diagonal of \cite[Section~3]{ACN4}.
Apply Lemma~\ref{lem:chain} to this single decider, fixing $C,K_7$
and the construction of $s=s(b)$ once and for all.
Write $z_b(x')$ for the point obtained by padding a $10b$-bit
string $x'$ with zeros to length $2^{10b}$ and applying the map
in the lemma. Thus $P_1(z_b(x'))=J_b(x')$.

\subsection{Lengths and decoding}

For each $h$ use $A,u,m,b,d$ of Section~\ref{sec:records} and put
\[
 e=\left\lfloor\frac{d}{4K_1}\right\rfloor,\qquad
 t=512(e+1)(s+1)^2,\qquad J=12(C+1),
\]
where $K_1$ is the recovery constant of Lemma~\ref{lem:recovery}.
Use a fixed lower cutoff on $h$ ensuring $e\ge1$ and the format
inequalities below. The possible input lengths are
\begin{align}
 N_0(h)&=2(2^m+h),\label{eq:even}\\
 N_i(h)&=2(2^{Jb}+h\,2^{Cb}+i)+1,\qquad 1\le i\le s.
 \label{eq:odd}
\end{align}
Here $h<2^m$ and $h\,2^{Cb}+i<2^{(C+1)b}$ since $s<2^{Cb}$
and $h+1\le2^b$. In particular
\[
 m+1\le\log N_0<m+2,\qquad Jb+1\le\log N_i<Jb+2.
\]
There is room for $10b$ bits at the even length, and for
$t(s+1)B=O((e+1)(s+1)^4)<2^{Jb}$ bits at every odd length.

On input length $N$, read the parity and remove the leading one
of $\lfloor N/2\rfloor$, rejecting if there is none. In either format
reject immediately after decoding $h$ if it is below the cutoff,
before recomputing any parameters. At an even
length the remainder must be $h$. Recompute $m$ and check the
leading exponent. At an odd length require an exponent $Jb'$ for
some positive integer $b'$. Divide the remainder by $2^{Cb'}$,
giving quotient $h$ and remainder $i$. Check the
recomputed $b=b'$ before generating the chain and checking
$1\le i\le s$. Reject any failed check. These operations are
polynomial in $N$ even on malformed lengths, since $h\le N$ and
at the odd lengths the $2^{O(b)}$ setup is performed only after
the leading exponent has been checked. The formats are unambiguous.

\subsection{The nondeterministic computation}

Guess a table $w$ on $h$ bits and verify that $w\in W_h$.
Construct the data of Lemma~\ref{lem:chain}. At even lengths use
$i=1$ for the suffix and the point $z_b(x')$ obtained from the
first $10b$ input bits. At odd lengths use the decoded $i$ and
parse the first $t(s+1)B$ input bits as $t$ blocks $(z_r,y_r)$
of the form in Lemma~\ref{lem:recovery}. The queried points in this
case are all the $z_r$. Ignore the other input bits.

Guess one tuple $H_i,\ldots,H_s$ in the syntax of
Section~\ref{sec:suffix}. Use bounded formula encodings and check
all node, index and depth bounds. For each queried point require
the tuple to pass the test of Lemma~\ref{lem:suffix} on every
sample in $\mathcal S(w,sB)$. Use the same tuple throughout.
A failed check rejects the branch. Otherwise the acceptance rule is
\[
\begin{array}{ll}
 N_0: & H_1(z_b(x'))=1_K,\\[2pt]
 N_i: & \displaystyle\bigoplus_{r=1}^t
              \langle H_i(z_r),y_r\rangle_{\mathbb F_2}=1.
\end{array}
\]
Define $U$ by existence of an accepting branch, including at
parameters that are not records.

\subsection{Bounding every branch}

Here $\log(sB)=O(b)=o(h)$, so Lemma~\ref{lem:samples} applies with
$p=h$ and $M=sB$. Table verification takes $2^{O(h)}$ time,
chain construction takes $2^{O(b)}$ time, and writing the tuple
and testing all queried points for one sample takes at most
$2^{O(d+b+\log(e+1))}$ time. Including the enumeration bound
$2^{h^{20}}$, the complete running time is at most $2^{h^{21}}$
for all sufficiently large valid parameters. This also covers
reading the input since $\log N=O(b)$ there.

For sufficiently large $N$ let
$g(N)=A(\max\{2,\lfloor\log N\rfloor\})$.
Then $g(N)\to\infty$ and $g(N)=O(\log\log N)$. On valid lengths,
$\log N=o(h)$, so monotonicity gives $g(N)\le A(h)$ eventually.
Consequently
\[
             \log(N^{1/g(N)})\ge m/A=128u .
\]
Thus $2^{N^{1/g(N)}}$ eventually dominates the running time on
every valid length. Each bounded range of $h$ contributes only
finitely many lengths. The same clock dominates polynomial rejection
time on malformed lengths, proving the claimed all-length bound.

\section{Selecting the hard lengths}\label{sec:choose}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
Take sufficiently large strict positive records $h$ from
Section~\ref{sec:records}. By \eqref{eq:hard-record} every accepted
table satisfies
\[
            D(w)>d+K_9(\ell+\log(h+1)),
\]
since the additive term is $O(b+u)=o(d)$. By
Lemma~\ref{lem:suffix}, every passing branch gives the true value
at every queried point. If all $D_j$ for $j\ge i$ are at most $d$,
the true suffix can be guessed by unfolding, and at least one
accepted table exists. Thus the language realizes the corresponding
true function on that length. This conclusion uses both completeness
and pointwise soundness.

\emph{All polynomials have depth at most $d$.}
Select $N_0(h)$. On its active bits $U$ equals $J_b$. The correlation
against every depth-at-most-$b$ function is at most $2^{-b}$.

\emph{Some polynomial has depth greater than $d$.}
Since $D_s\le K_7\ell=o(d)$, the index
$i=1+\max\{j:D_j>d\}$ lies in $[2,s]$. Select $N_i(h)$.
The suffix is shallow, while $D_i>d-K_7\ell$ by the one-step bound.
On the active bits $U$ equals $\Phi_{P_i}^{\oplus t}$. If a
function $Q$ of depth at most $d/4$ had correlation greater than
$2^{-e}$, Lemma~\ref{lem:recovery} would give
\[
        D_i\le d/4+K_1(e+\ell)\le d/2+o(d),
\]
a contradiction.

Both bounds hold in the presence of the ignored bits. Fixing those
bits preserves any strict excess of absolute correlation for at
least one restriction, by averaging the signed correlations.
Fixing inputs cannot increase depth. The depth threshold and the
negative logarithm of the correlation bound both grow faster than
$\log N$, since
\[
 \frac b{\log N_0}\ge\frac{Am}{m+2}\longrightarrow\infty,\qquad
 \frac{\min(d/4,e)}{\log N_i}
     \ge \frac{Ab}{8K_1(Jb+2)}\longrightarrow\infty .
\]

Finally, use formula balancing as in Spira~\cite{Spira} and
\cite[Lemma~2.1]{ACN4}. For $L\ge6$ leaves there is a subtree with
between $L/3$ and $2L/3$ leaves. Descend to a largest child while
the current subtree exceeds $2L/3$. Replacing the chosen subtree
by a constant leaves at most $2L/3+1\le5L/6$ leaves. Compute the
subtree and the two constant restrictions in parallel and select
the answer in at most three more levels. Below six leaves depth
four suffices. Recursion gives depth at most
$4+3\lceil\log_{6/5}L\rceil\le30(1+\log L)$.
For each fixed $a$, eventually the available depth dominates
$30(1+a\log N)$ and the negative log correlation bound dominates
$a\log N$. The chosen lengths are distinct by decoding. They form
the required infinite set $I$, independent of $a$.
\end{proof}

The proof makes its choice of parity and index only after fixing a
record. Neither the record test nor the choice of a hard length enters
the machine description.

\section*{Preparation and review}
OpenAI Codex agents developed the arguments and drafted the text.
Other agents in the same model family checked the proofs informally.
This preprint has not undergone peer review or formal verification.

\end{document}